\pdftrailerid{}
\RequirePackage{fix-cm}
\documentclass[12pt,letterpaper]{article}
\usepackage[textwidth=5.85in,textheight=8.28in,headheight=20pt,headsep=20pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,graphicx,booktabs,array,xcolor,fancyhdr,tikz,tabularx,needspace,titlesec}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172F40}
\definecolor{teal}{HTML}{006961}
\definecolor{rust}{HTML}{A34629}
\definecolor{grayblue}{HTML}{496170}
\hypersetup{pdftitle={Can Incomplete Generator Outage Records Reverse Transmission Investment Decisions?},pdfauthor={Justin Candler},colorlinks=true,linkcolor=teal,urlcolor=teal}
\titleformat{\section}{\sffamily\large\bfseries\color{ink}}{\textcolor{teal}{\thesection}}{.7em}{}
\titleformat{\subsection}{\sffamily\normalsize\bfseries\color{teal}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{18pt plus 3pt}{8pt}
\titlespacing*{\subsection}{0pt}{13pt plus 2pt}{5pt}
\newcommand{\captext}[2]{\par\smallskip\noindent{\small\sffamily\color{grayblue}\textcolor{teal}{\bfseries #1}\enspace #2\par}}
\begin{document}
\color{ink}\pagenumbering{roman}
\thispagestyle{empty}
\noindent{\color{teal}\sffamily RESEARCH PREPRINT\hfill JANUARY 2027}\par
\noindent\textcolor{teal}{\rule{\linewidth}{1pt}}
\vspace{34pt}
\begin{center}
{\sffamily\bfseries\fontsize{23}{28}\selectfont Can Incomplete Generator Outage\\Records Reverse Transmission\\Investment Decisions?\par}
\vspace{12pt}
{\large\color{grayblue}Restoration uncertainty, measurement sufficiency,\\and network amplification\par}
\vspace{18pt}\includegraphics[height=1.65in]{Nous-Black.png}\par
\vspace{14pt}
{\large Justin Candler}\par
{\sffamily\small Nous Enterprises}
\end{center}
\vfill
\noindent\textcolor{teal}{\rule{\linewidth}{.5pt}}\par
\noindent{\sffamily\small\color{grayblue}Mathematical analysis and synthetic experiments\hfill Lean 4 companion}
\clearpage
\linespread{1.17}\selectfont
\section*{Abstract}

A planner has funds for one of two transmission upgrades. An outage report places a generator's return on one side of a peak. A later correction moves it across the peak. Can that correction alone change the preferred upgrade? We separate a change in the physical system from a change in its representation and evaluate the alternatives by expected unserved energy. In a one-hour model with exact deficit indicators, known population availability, one-way binary omissions and no sampling error, the same records and audit totals permit loss differences from \ensuremath{-}15.75 to +11.25 MWh. With storage, delaying one restoration on one class of paths can make agreement with an independent-path benchmark alternate at every candidate date. The number of adjacent decision runs determines the exact number of truthful timestamp comparisons needed to resolve the decision. The value of a correction also depends on the network. Lossless transport constrains the change in the difference of losses to the missing energy. A family of sparse direct-current networks with identical reactances admits exponentially larger changes as demand and other ratings grow. When total availability is unknown, two physical laws on a 17-bus network give identical reports yet favor opposite lines by 1 MWh each. One law hides availability on just \(2/3977\) of the probability mass. Equalizing line ratings eliminates that reversal. We give proofs, synthetic checks and a Lean companion for selected steps. No operator event histories enter the results. Whether the mechanisms change investment rankings in practice remains an empirical question.

\clearpage\pagenumbering{arabic}\linespread{1.29}\selectfont

\section{What a restoration time can decide}

A generator can be unavailable at noon, partially available in the afternoon and fully restored in the evening. The end of a particular restriction and the return of all capacity can then be different events. Suppose a planner can reinforce a corridor from a neighboring area with spare capacity before the evening peak, or a second corridor with support the next morning. A battery makes the first offer useful even if it ends before demand rises. Which corridor matters depends on what remained unavailable and for how long. An accurate count of outage hours across the fleet cannot locate that energy in time.

The problem becomes harder when the same records play two roles. An analyst might replay observed generator paths together, then draw paths independently across resources to ask how much their dependence matters. If the preferred corridor changes, the comparison looks like evidence that correlated physical failures affected the investment decision. The reported paths may already share a reporting error. Breaking their dependence removes some of that error along with any physical association. A comparison can be measured precisely and still answer a different question from the one the planner intended.

Consider a concrete preview. Two areas occasionally lack 75 megawatts each. A third sometimes has 75 megawatts to spare. Under independent physical availability the first line saves 9 megawatt-hours more in expectation. Hide availability whenever the first area has a deficit. The recorded comparison now favors the second line by 6.75 megawatt-hours. Drawing independent paths from the same recorded marginals restores the first line's advantage at 4.5 megawatt-hours. Every expectation in this example is exact. Sampling more records generated by the same rule will reproduce the discrepancy.

This example poses three questions in a natural order. Which physical decisions fit a given record? Which further observations would distinguish them? How large can the consequence of a remaining ambiguity be? We use one difference in expected unserved energy throughout, first varying the observation rule, then the time of restoration, and finally the network that translates available capacity into served demand. For the network comparison we change a physical capacity directly. Its role is to measure how far apart two candidate physical histories can be. We then return to the original identification problem. We give both histories exactly the same observable distribution by allowing a recovered unit to remain coded as unavailable. On a particular network, the discrepancy involves about one record in two thousand in population probability. Across the network family that probability can approach zero while opposite expected preferences remain one MWh apart on either side of zero.

This final example relaxes an audit restriction imposed earlier. When a reliable external source gives the true availability rate of the only uncertain unit, the mixture weight in the example is known. Without that information a small fraction of ambiguous observations can be decisive. The distinction tells the planner which independent measurement would defeat each counterexample.

The restriction to one reliability criterion is deliberate. A preference here means lower expected unserved energy over the stated horizon for two specified alternatives. The comparison leaves capital cost, lead time, production cost, resilience outside the sampled conditions and the distribution of customer harm unspecified. Even a fully identified reliability advantage can be too small to justify a project's cost. Conversely, a failure to identify the better alternative can be useful if it tells the analyst exactly which measurement could settle the comparison.

\subsection{How this question differs from dependence alone}

Candler (2026) asks when reported outage information distinguishes the preferred transmission upgrade. We retain the comparison of two designs and move the uncertainty upstream. Here even a complete probability distribution of recorded paths can have several physical explanations. An analyst with unlimited access to the recorded distribution still needs assumptions about the process that produced it. Later sections ask what happens if those assumptions concern a single restoration time, then remove the assumption that power can be freely routed.

A useful distinction throughout is between a wrong inferred winner and a wrong inference about the effect of dependence. A record may favor the wrong line while leaving joint and independent calculations in agreement. It can also give the right joint winner and the wrong independent winner. We reserve the term \emph{manufactured reversal} for a strict disagreement in the reported comparison when the two physical evaluations strictly agree. Specifying the four evaluations prevents a change in one sign from silently standing in for the whole claim.

\section{Prior work and the scope of the contribution}

Chronological adequacy studies already recognize that the capacity available during a shortage depends on weather, prior use of storage and the sequence of demands. The Energy Systems Integration Group (2021) explains why moving from isolated peak hours to chronological simulation changes the treatment of energy-limited resources. Murphy, Sowell and Apt (2019) model the timing of failures and recoveries as a function of temperature. Their work gives a physical reason for dependence among units. Our independent physical examples deliberately remove that reason. They test whether a reporting mechanism alone could produce a sign pattern that might otherwise be interpreted as a physical effect.

In the language of measurement error the hidden-return example is one-sided misclassification. Molinari (2008) relates observed probabilities to latent cell probabilities through restrictions on a misclassification matrix. For a finite state space one may instead keep track of the amount moved between cells. The latter description makes it particularly easy to ask which errors occur exactly when one of the lines could have helped. An archive that marks an unresolved return explicitly can impose different constraints from a field that silently treats the generator as unavailable.

The statistical question belongs to partial identification. If the observable distribution constrains a set of latent laws, one can ask whether a conclusion holds throughout that set. Masten and Poirier (2020) study how far assumptions can be relaxed before a conclusion breaks down. Our finite calculation has a related logic. It tracks two inequalities at once because hiding availability also weakens the independent benchmark. More missing mass need not make a reversal easier when the mass is specified exactly. An elementary allocation argument fills the most favorable cells first. We make no inference claim about estimated frontiers.

Once candidate histories have labels, selecting observations is a separation problem. The test cover literature asks how to distinguish objects using a small set of tests (de Bontridder et al., 2003). We only need to separate objects with different decisions. On a single timeline the tests are ordered, linking the adaptive calculation to ordered decision trees (Hu \& Tucker, 1971). Rivest et al. (1980) and Pelc (2002) show why errors and the set of legal questions matter in search problems. Our exact counts for truthful timestamps are elementary consequences of that structure. The substantive question is whether the chronology of an upgrade comparison can force every adjacent date to carry a different label.

The final step concerns permissible power flows. Cut arguments for capacitated networks go back to Ford and Fulkerson (1956). In a direct-current approximation, flows must additionally agree with bus angles. Cycle formulations expose the extra restrictions directly (Hörsch et al., 2018). Nonlocal effects of changes in network connections are familiar from work on supply networks (Witthaut \& Timme, 2013). Effective resistances of ladders have explicit recurrences (Çınkır, 2015). Schäfer et al. (2022) also demonstrate the consequences of modifying lines in an experimental power network. Our comparison keeps the connections and susceptances fixed while varying generator capacity and comparing two line-rating increments. Baker and Gangammanavar (2024) relate marginal prices to circuit laws. A congestion price describes a marginal value at an operating point. Here we compute a finite difference between two optimized losses after a finite reduction in capacity. To infer such a change from a marginal value alone one would have to control changes of the binding constraints along the entire perturbation. Strake et al. (2019) analyze the decline of flow changes with distance after a link failure. In the ladder below a small coefficient for a remote line appears in the denominator when solving for the largest transfer consistent with a binding rating. A small flow response and a large change in feasible dispatch are therefore compatible. The recurring numerical factor in the ladder is familiar. What matters here is how it enters an optimal shortage difference and whether both initial and final preferences are strict.

Taken together, these results motivate two specific constructions. One combines independent physical trajectories, selective delay and a benchmark that preserves within-resource timing. The other combines a degree bound, equal reactances and a strict reversal for two fixed increments in the same network. Both constructions can be checked without a claim of historical priority. A result on reporting errors in another application or a result stated in terms of the sensitivity of power transfers could imply some of the same mathematics.

\section{The decision and the record}

For each candidate history \(h\), let \(\ell_g(h)\) be the minimum unserved energy of grid \(g\) over a finite horizon. We use \(0\) for the original grid and CA and CB for the alternatives. These labels identify designs, even in examples where only one of the letters names a bus. Dispatch can vary across histories and designs. It has full knowledge of the horizon unless we explicitly give a causal implementation. Let \(\mu\) be a probability law over histories. Define

\[
 \begin{gathered}L_g(\mu)=\sum_h\mu(h)\ell_g(h),\qquad
 B(\mu)=L_0(\mu),\\ D(\mu)=L_{CA}(\mu)-L_{CB}(\mu).\end{gathered}
\]

Each quantity has units of megawatt-hours (MWh). A one-hour block at a constant flow of one megawatt (MW) carries one MWh. Positive \(D\) means CB sheds less load. Subtracting the saved energy of CB from that of CA gives \(-D\), a useful sign check when the narrative refers to savings. The expectation here averages optimized losses. Dispatching once at average availability generally solves a different optimization problem.

\subsection{Materiality and abstention}

Fix a nonnegative fraction \(\tau\). Declare CA when \(D<-\tau B\), CB when \(D>\tau B\), and abstain otherwise. Always abstain if \(B=0\). Numerical examples use \(\tau=0.01\). This fraction is a transparent convention for the examples. It carries no regulatory significance. At equality the margin is exhausted. A real decision could also require an absolute energy improvement and a cost test. We return to scale when studying long sequences of switches.

For a vector of resource paths write \(\Pi\mu\) for the product of its marginal path laws. We specify the coordinates separately in each construction. Shared demand is deterministic in the chronological examples. A product draw keeps every hour of one path together, even when the path was reported incorrectly. Let \(O\) map a physical law to the distribution of the reported inputs. A randomized reporting rule is allowed. From one physical law the analyst can form four scores.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 1.}{Four ways of evaluating the same pair of upgrades}\medskip \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rr@{}}\toprule
Input & Joint & Independent\\
\midrule
Physical & \(D(\mu)\) & \(D(\Pi\mu)\)\\
Reported & \(D(O\mu)\) & \(D(\Pi O\mu)\)\\
\bottomrule\end{tabular*}\end{minipage}\par\medskip

Apply the baseline rule to the law in the corresponding cell. Baselines coincide within each row in the main reporting examples. A reversal within a row requires the two strict winners to differ. A switch down a column instead measures disagreement between a physical decision and its reported proxy. The product law is a diagnostic intervention on a distribution. Redrawing paths independently might combine resources in ways that never occur under joint weather conditions. It is not a proposed forecast.

\subsection{What information would settle the question?}

Write \(r_0\) for a fixed distribution of records and let \(\mathcal F(r_0)\) contain all physical laws and reporting mechanisms consistent with the records and audit restrictions. A decision is identified if every feasible pair produces the same decision label. If the set is empty, the assumptions contradict the record. We treat that case as a failed model check. With more than one feasible label, reporting an interval or requesting evidence is preferable to choosing a particular latent history without justification.

We impose restrictions separately in each application. In the one-hour audit the deficit indicators are error-free, reports can hide binary availability but cannot invent it, the true availability rate is known, and population probabilities have no sampling uncertainty. The storage example applies a deterministic delay chosen using other resources' paths. The last network example instead imposes an upper bound on hidden availability with no independent audit of its total. A premise from one calculation cannot be carried into another without checking it.

This definition accommodates both continuous probabilities and finite lists of candidate restoration times. In the first case we will solve for extremal contrasts. In the second we will ask which binary observations distinguish different labels. Both calculations assume the candidate set is specified. Leave out a partial return or a second restriction and a formally correct calculation can be overconfident.

\section{How a reporting error manufactures disagreement}

The simplest network separates misreporting from physical dependence. Here C is the exporter. The direction of support will change in the storage construction, where C is the location of the shortage.

Let X and Y indicate 75 MW deficits at A and B. Let Z indicate a 75 MW surplus at C. There is no existing route for that surplus. Adding one 75 MW corridor serves the corresponding deficit whenever Z is one. With p, q and r denoting the three probabilities, expected unserved energy on the unchanged grid is \(B=75(p+q)\). The upgrade contrast and the contrast after making the three coordinates independent are

\[
D=75E[(Y-X)Z],\qquad D_{\rm product}=75(q-p)r.
\]

Assume the physical law is independent with \((p,q,r)=(0.5,0.3,0.6)\). Both contrasts equal \ensuremath{-}9 MWh. Now suppose the analyst receives the binary field \(Z'=Z(1-X)\). This models selective underreporting of availability, or coding a hidden recovery as unavailable. It does not describe ordinary right censoring with an observed censoring flag. The operator archive may carry more information than this binary field.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 2.}{What selective omission does to the comparison}\medskip \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rrr@{}}\toprule
Quantity & Physical & Reported & Product\\
\midrule
Expected CA loss, MWh & 37.5 & 60 & 48.75\\
Expected CB loss, MWh & 46.5 & 53.25 & 53.25\\
CA minus CB, MWh & \ensuremath{-}9 & +6.75 & \ensuremath{-}4.5\\
Contrast divided by 60 MWh & \ensuremath{-}15\% & +11.25\% & \ensuremath{-}7.5\%\\
\bottomrule\end{tabular*}\end{minipage}\par\medskip

Only the recorded comparison reverses. The two inputs are \(O\mu\) and \(\Pi(O\mu)\). A control comparing \(O\mu\) with \(O(\Pi\mu)\) gives identical laws whenever \(\mu\) is independent. These operations do not generally commute. Reapplying O to the product of already masked records can mask twice. The control requires a specified latent model and an observation rule. It does not recover unknown truth from the observed records.

One can see the discrepancy directly in the energy saved. Since X and Y have probabilities 0.5 and 0.3, their deficits sum to 60 MWh in expectation. Under independence CA can serve 22.5 MWh and CB can serve 13.5 MWh. Under the recorded rule CA never serves a deficit, while CB serves \(75(0.5)(0.3)(0.6)=6.75\) MWh. Its loss is unchanged by the move to the reported product because Y remains independent of the recorded availability. CA starts serving some load again once the association between X and the recorded surplus is broken.

The example conditions the reporting error on information about another area. That is a strong assumption. Its value is that we can relax the deterministic rule to a probability of omission and ask how much selectivity is necessary. We can also disallow access to some of the coordinates and measure the resulting change in the threshold.

\subsection{A precise threshold for the amount hidden}

Divide energy by 75. Relabel the deficit areas if necessary so \(d=p-q>0\), and let \(t=\tau(p+q)\) for a strict materiality fraction \(\tau\ge0\). The available masses in the four deficit cells 10, 01, 00 and 11 are \(a,b,c,e\). Under independence they equal \(p(1-q)r,(1-p)qr,(1-p)(1-q)r,pqr\). Only the first two affect the contrast. A mask removes masses \(m_i\) between zero and the available mass of each cell. Let \(w=\sum_i m_i\). At this exact w the recorded contrast increases by \(m_{10}-m_{01}\), while the magnitude of the product contrast falls to \(d(r-w)\).

Every such allocation is attainable under a randomized binary reporting rule. In a cell with positive available mass \(a_i\), erase a fraction \(m_i/a_i\) of available cases using a conditional coin flip. In an empty cell erase nothing. The only information lost in passing from that rule to the four masses concerns which individual cases were hidden. It cannot affect either contrast in this one-hour model.

\textbf{Proposition 1. Exact omitted mass.} For \(0\le w\le r\), a material recorded reversal is possible exactly when

\[
\min\{w,a,2a+c+e-w\}>dr+t,\qquad d(r-w)>t .
\]

Indeed the gain is at most the total hidden mass and at most a. It is also \(2m_{10}+m_{00}+m_{11}-w\), giving the third bound. Fill 10 first, then the two neutral cells, then 01. This achieves the minimum of all three upper bounds. Equality at either materiality boundary fails the strict test. The criterion quantifies existence. Many masks at the same cost do not reverse the ranking.

\textbf{Corollary 1. An upper bound on omissions.} If at most W may be hidden, write \(L=dr+t\). Existence is equivalent to

\[
L<\min\{W,a,r-t/d\}.
\]

Keep the omissions in cell 10 and restore all others. Restoring 01 improves the joint contrast, and restoring 00 or 11 leaves it unchanged. All three restorations increase the magnitude of the independent contrast whenever their mass is positive. Conversely choose any mass strictly between L and that minimum. This proves the result also for real-valued masses. Lean checks the rational version. When feasible, L is an infimum. Strict materiality prevents attainment at L. If p equals q the product contrast is zero and no strict reversal is possible. A zero baseline requires abstention.

At the specified probabilities and 1\% margin, \(L=0.128\). The original rule hides 0.30. A targeted rule hiding 0.129 yields +0.675 and \ensuremath{-}7.065 MWh. Exactly 0.128 gives +0.6 MWh, a tie with the margin. The exact feasible interval is \((0.128,0.56)\). Its upper end comes from the weakening product comparator. These are unconditional probability masses, not percentages of missing spreadsheet rows. The lower boundary is \(21\tfrac13\)\% of actually available cases.

\subsection{What the reporting mechanism can observe}

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 3.}{The information available to the reporting rule}\medskip \begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
Rule & Threshold or restriction\\
\midrule
Uniform thinning of available cases & Impossible\\
Hide a fraction k whenever X is one and Z is available, ignoring Y & k must exceed 64/105. The infimum of overall mass is 32/175, about 18.29\%.\\
Hide entire binary cells only & 21\%, attained by cell 10 alone\\
Split cells arbitrarily & Strictly above 12.8\% under a budget cap\\
\bottomrule\end{tabularx}\end{minipage}\par\medskip

If each available case is retained with the same conditional probability \(\rho\) in every deficit cell, both contrasts are multiplied by \(\rho\). This holds even for dependent truth. The sign cannot reverse, though either comparison may cease to meet the threshold. If the retention probability is constant only within weather strata, pooling strata can invalidate the proportionality. The restricted rule erases \(0.21k\) of the decision-relevant 10 cell and \(0.09k\) of neutral 11. Whole-cell masking must erase 10 to improve the contrast. The 21\% cost then suffices. Random splitting represents a conditional recording probability or a finer underlying state space. It is a substantive modeling choice.

\subsection{Why the feasible region closes again}

In the numerical case the favorable cell has mass 0.21. The two neutral cells hold 0.30 together. Until the mask reaches 0.21, every additional favorable omission raises the contrast by 75 times its mass. From 0.21 to 0.51 the analyst can keep the joint contrast at its maximum by hiding neutral cases. Beyond 0.51 each further omission must erase some of the available energy that helped CB alone. By mass 0.56 the independent comparison is already at its materiality boundary, since \(75(0.2)(0.6-0.56)=0.6\). Thus a requirement to account for all missing mass changes the question even if its distribution over cells is unknown.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=14cm,y=.205cm,font=\small\sffamily]
\fill[teal!8] (.128,-10) rectangle (.56,10);
\foreach \y in {-9,-6,-3,0,3,6,9}{
\draw[grayblue!22](0,\y)--(.60,\y);
\node[left,grayblue] at (0,\y){\y};}
\draw[grayblue] (0,0)--(.60,0);
\foreach \x/\lab in {0/0,.128/.128,.21/.21,.30/.30,.51/.51,.56/.56,.60/.60}{
\node[below,font=\scriptsize\sffamily] at (\x,-10){\lab};}
\draw[grayblue,densely dotted](0,.6)--(.60,.6) (0,-.6)--(.60,-.6);
\draw[teal,line width=1.1pt](0,-9)--(.21,6.75)--(.51,6.75)--(.6,0);
\draw[rust,line width=1.1pt,dashed](0,-9)--(.60,0);
\draw[grayblue,dashed] (.128,-10)--(.128,.6) (.56,-10)--(.56,-.6);
\draw[teal,fill=white,thick] (.128,.6) circle[radius=2pt];
\draw[rust,fill=white,thick] (.56,-.6) circle[radius=2pt];
\node[above,teal] at (.36,6.8){Best joint score};
\node[below,rust] at (.355,-4.5){Product score};
\end{tikzpicture}
\captext{Figure 1.}{Loss differences in MWh against total hidden probability. A strict reversal is possible only inside the shaded interval. The dotted lines are the two decision thresholds. The open circles exclude equality.}
\end{figure}

Under a budget the analyst can always leave some capacity to hide cases unused. The strict lower endpoint then has a simple interpretation. It is the mass needed to remove CA's original physical advantage and cover the additional margin. No rule at that exact boundary achieves a material reversal. Statements about the smallest error capable of reversing a decision need to specify whether the error varies continuously or in discrete records. For example, whole-cell masking has an attainable minimum here. Replacing it with arbitrary fractions changes both the value and attainment.

\section{What an audit identifies}

The threshold calculation starts from an independent physical law. A planner working backward from an archive faces a harder problem. Even an audit that recovers the exact frequency of physical availability might leave the association between that availability and the two areas' shortages unknown.

\textbf{Proposition 2. A sharp audit interval.} For the following record and audit totals, the set of possible physical joint contrasts is precisely \([-15.75,11.25]\) MWh.

Drop independence of true availability from the deficits. Keep the X,Y table, exact physical availability 0.60, the recorded table and the one-way error restriction. A hidden availability is allowed only where the record says unavailable.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 4.}{Two physical explanations for one recorded distribution}\medskip \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rrrr@{}}\toprule
Cell & Total & Recorded & CA world & CB world\\
\midrule
10 & .35 & 0 & .30 & 0\\
01 & .15 & .09 & .09 & .15\\
00 & .35 & .21 & .21 & .35\\
11 & .15 & 0 & 0 & .10\\
Total & 1 & .30 & .60 & .60\\
\bottomrule\end{tabular*}\end{minipage}\par\medskip

Each column of true available masses lies between the recorded and all-case columns. The difference from the recorded column is exactly the mask. Both examples hide .30, and both have physical product contrast \ensuremath{-}9 MWh. The first gives a physical joint contrast of \ensuremath{-}15.75 MWh. The second gives +11.25 MWh, hence a physical reversal. The same data therefore accommodate both a manufactured and a genuine reversal in this benchmark.

For sharpness, b is at least .09 while a is at most .30 because b and c together require .30. Also b is at most .15 and a is nonnegative. These inequalities bound 75(b\ensuremath{-}a). The two displayed worlds attain the extremes, and convex mixtures preserve all constraints. Lean constructs each rational intermediate world directly.

\textbf{The audit quantity that matters.} The missing quantity is the difference between hidden available mass in cells 10 and 01. If this difference is h, the latent contrast is \(6.75-75h\). At a 0.6 MWh margin, h below .082 certifies CB and h above .098 certifies CA. Equality fails the relevant strict test. A validated bound across those discordant states is more useful here than a more precise overall missingness count. Operational use would require defining those states before outcomes and obtaining independent restoration evidence.

The two endpoints concern the joint physical score. Because the product score stays at \ensuremath{-}9, the upper endpoint gives a physical disagreement with the independent benchmark, whereas the lower endpoint gives agreement. The observed pair of scores is fixed in both cases. If an audit instead bounds h between two numbers, the largest feasible h gives the smallest feasible contrast. Certification of CA therefore needs the \emph{lower} bound on h above 0.098. Certification of CB needs the \emph{upper} bound below 0.082. An interval lying wholly inside the intervening band identifies abstention under our convention. An interval crossing a boundary can leave the label unresolved.

\subsection{Two negative controls and their limits}

Consider a paired control that passes both comparison laws through one reporting channel. Keep the same deficit table and availability rate, but use true available masses (.26, .15, .10, .09) in the stated order. X and Y are still independent of each other. Z now depends on them. The physical product comparison has available masses (.21, .09, .21, .09). On both sides, hide half of availability in 10 and leave all other cells unchanged.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 5.}{Applying one observation rule to both laws}\medskip \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rr@{}}\toprule
Contrast (MWh) & Joint & Product\\
\midrule
Physical & \ensuremath{-}8.25 & \ensuremath{-}9\\
After the identical reporting rule & +1.50 & \ensuremath{-}1.125\\
\bottomrule\end{tabular*}\end{minipage}\par\medskip

Both physical contrasts favor CA. Both reported contrasts clear the \(\pm\)0.60 MWh margins in opposite directions. This comparison takes the product \textbf{before} applying the reporting rule to the second arm. The shift for a law with available mass a in cell 10 is 75a/2. Applying the same rule to two different laws shifts the two contrasts by different amounts. The result limits the interpretation of a paired negative control even when the analyst knows the true marginals. Reversal.pairedShift and Reversal.pairedFailure formalize this calculation.

A stronger defense might require the observation map to act separately on each path. For independent physical inputs and independent reporting randomness across coordinates, applying such a channel preserves independence. To see this, sum the product of marginal input probabilities times the product of conditional output probabilities over all inputs. Each sum separates and gives exactly one output marginal. This argument fails if the reporting randomness has an unobserved common cause. It also does not protect a comparison made on dependent physical inputs.

For a dependent example take a signed deficit path with exactly one unit shortage in one of two hours and one of two areas. The sign gives the area in the same order as \(Y-X\). Availability is a separate two-hour path. With a 75 MW unit and a single hour of shortage the original-grid loss is always 75 MWh.

We can now test a filter applied identically to every backup path. Let a be the signed deficit direction and z binary availability over two hours. Take the following joint law, with contrast \(75\,\mathbb E[a\cdot z]\).

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 6.}{Two-hour paths under a duration filter}\medskip \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rr@{}}\toprule
Deficit direction & Availability & Probability\\
\midrule
(\ensuremath{-}1,0) & (1,0) & 0.3\\
(1,0) & (1,1) & 0.2\\
(\ensuremath{-}1,0) & (0,0) & 0.3\\
(0,\ensuremath{-}1) & (0,0) & 0.2\\
\bottomrule\end{tabular*}\end{minipage}\par\medskip

Replacing z by \((z_1z_2,z_1z_2)\) suppresses one-hour availability. It commutes with independently drawing the two complete paths because it acts only on z. Exact enumeration checks equality of the entire resulting distributions. Yet the joint and product scores move from (\ensuremath{-}7.5, \ensuremath{-}18) to (+15, \ensuremath{-}9) MWh. Commutation still permits a manufactured disagreement when the physical paths are dependent. If the original law is already a product, this particular mechanism cannot introduce dependence.

The first row of Table 6 explains the change. Its isolated pulse of availability coincides with a negative deficit direction. Eliminating that pulse raises the joint contrast by \(75(0.3)=22.5\) MWh. Under independent redrawing the pulse sometimes meets a positive deficit and sometimes misses the shortage altogether. The corresponding increase is only 9 MWh. Passing a commutation test settles an algebraic question about the order of operations. It does not settle the sign of either resulting investment calculation.

The second hour in this example gives the reporting rule a duration to act on. Storage introduces a different kind of dependence across hours. Energy imported while a generator is down may still be available at a later peak. This raises a practical question about records that bound the return time but do not determine it. Is testing the earliest and latest possible returns sufficient?

\section{How one uncertain recovery can change the answer repeatedly}

Here C becomes the load center. CA and CB denote alternative connections to sources A and B. The two designs have equal ratings and face the same fixed sequence of demand peaks. We will vary the reported value of one return time for a specified class of paths. Each candidate report describes a single transition back to service. Across candidates the physical law never changes.

\textbf{Theorem 1. Repeated changes in agreement.} For every integer \(N\ge2\) there is an independent physical law over three paths for which the joint and product evaluations both strictly favor CA. For the same law there are N successively later reporting conventions. Under these conventions the reported product always strictly favors CA while the reported joint winner alternates every day, with a strict one-percent margin.

Take any finite number N of days. Each day has one hour for importing energy into an empty or partially filled lossless store at C, followed by a one-hour demand peak. The other 22 hours have no load. Storage begins empty and can end empty. Each upgrade connects a backup site to C. Its rating, the local generator capacity, storage energy capacity in MWh and hourly charge and discharge limits are all numerically equal to the largest peak. An arbitrary common rescaling can make each upgrade 75 MW. The backup sites only offer energy immediately before peaks. The local generator is unavailable until a single recovery at a day boundary and stays available thereafter.

Three independent random variables select \textbf{whole trajectories}.

\begin{itemize}
\item A fair bit gives site A either every daily offer or only the odd-day offers.
\item A second fair bit gives site B either no offers or only the even-day offers.
\item The local generator is already back at the start of day one with probability 3/4 and returns at the start of day two otherwise. The outage started before the horizon.\end{itemize}

An offer equals that day’s peak. On each offline day a connected eligible backup can charge exactly what the peak needs. No strategy can serve more than the total energy offered through that corridor before restoration. Serving each eligible peak immediately achieves this upper bound. Once the generator returns, it covers every peak directly. This proves the dispatch reduction despite optional carryover. A causal policy that charges available energy into free space and serves current demand before discarding energy achieves the same loss. The network calculations below use full-horizon optimization. Removing storage makes all three grids identical in loss because no backup can send power during a peak.

The physical joint and product comparisons both favor CA by 0.25 MWh in the unscaled example. In each case the generator misses only the first peak with probability one quarter. A can always supply that peak and B never can. Thus the physical original-grid loss is 0.25 MWh, the CA loss is zero and the CB loss is 0.25 MWh. Now consider a deliberately selective reporting rule. Only when A supplies odd days exclusively and B supplies even days does the analyst see k offline days instead of the true zero or one. This can only delay a return. It is a model of reporting error. There is no evidence that the operators use this rule.

For k offline days let o and e be the sums of odd and even peaks, \(u=o+e\) and \(z=e-o\). The alternating pair has contrast z. On the other three configurations the contrast is \ensuremath{-}1 when the true outage lasts one day and zero otherwise. The reported joint score J, the product-of-recorded-paths score P and the common baseline satisfy

\[
16J=4z-3,\qquad 16P=2(z-u)-3,\qquad 16B=4u+3.
\]

To derive the first identity, partition the reported law by the two fair bits. The alternating configuration has mass one quarter and contributes \(z/4\). Each of the other three configurations has probability one quarter of a one-day outage conditional on that configuration. A offers the first peak and B cannot serve it. Their combined contribution is \(-3/16\). On the original grid the corresponding two terms are \(u/4\) and \(3/16\). The baseline depends on duration alone, which explains why it is common to the two reported evaluations.

The product calculation independently redraws the three complete reported paths. At duration k the four backup combinations have contrasts \(z,-o,e-u,-u\). These correspond in order to odd-only A with even-only B, odd-only A with no B, daily A with even-only B, and daily A with no B. Their mean is \((z-u)/2\). The duration distribution puts mass 1/4 on k, 3/16 on one and 9/16 on zero, adding masses when k is one. This comparison preserves each path distribution, including persistence. It does not shuffle hours.

\textbf{Choice of peaks.} Use first peak 1 and subsequent peaks \(2.1(1.1)^{i-2}\) on days \(i\ge2\). Each new peak reverses the sign of z and multiplies its magnitude by 1.1. Summation gives \(21|z|=u+20\). On even k, u is at least 3.1. Substituting these identities proves \(100P<-B\) throughout, while \(100J<-B\) on odd k and \(100J>B\) on even k. Thus a physical law with independent paths and no reversal can produce an arbitrary number of successive switches between agreement and a material reversal. This is an existence result across a family of horizons. It does not predict frequent flips in typical records.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 7.}{Storage and the timing of restoration, in MWh}\medskip \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rrrr@{}}\toprule
Days & Base & Joint & Product & Outcome\\
\midrule
1 & 0.4375 & \ensuremath{-}0.4375 & \ensuremath{-}0.4375 & Both CA\\
2 & 0.9625 & +0.0875 & \ensuremath{-}0.4375 & Reversal\\
3 & 1.54 & \ensuremath{-}0.49 & \ensuremath{-}1.015 & Both CA\\
4 & 2.17525 & +0.14525 & \ensuremath{-}1.015 & Reversal\\
5 & 2.874025 & \ensuremath{-}0.553525 & \ensuremath{-}1.713775 & Both CA\\
6 & 3.6426775 & +0.2151275 & \ensuremath{-}1.713775 & Reversal\\
7 & 4.48819525 & \ensuremath{-}0.63039025 & \ensuremath{-}2.55929275 & Both CA\\
8 & 5.418264775 & +0.299679275 & \ensuremath{-}2.55929275 & Reversal\\
\bottomrule\end{tabular*}\end{minipage}\par\medskip

The table gives exact unscaled MWh. For example the fourth baseline is 2.17525 MWh. All materiality tests use the full values. The largest peak is 3.7202781. A planner checking just days one and seven would find agreement at both endpoints and miss three reversals in between. With storage removed, no comparison has a ranking. The same mechanism can also be tested with peaks 1, 2, 6, 18 and successive multiples of three. After k days the total in that sequence is \(3^{k-1}\). For day \(k+1\) the new peak is twice this total. Its sign in the alternating sum determines the new sign irrespective of the previous imbalance. This gives a useful control because the dominance of the latest day is immediate. The slower sequence above demonstrates that no such dominance over cumulative energy is necessary. Both variants passed the flow and product checks for all 29 durations over horizons 2, 3, 4, 8 and 12.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.94cm,y=1.45cm,font=\small\sffamily]
\foreach \y in {-2.5,-2,-1.5,-1,-.5,0,.5}{
\draw[grayblue!22] (.6,\y)--(8.5,\y);
\node[left,grayblue] at (.6,\y) {\y};}
\draw[grayblue](.6,0)--(8.5,0);
\foreach \x in {1,...,8}{\node at (\x,-2.88){\x};}
\draw[teal,thick] plot[mark=*] coordinates {(1,-.4375)(2,.0875)(3,-.49)(4,.14525)(5,-.553525)(6,.2151275)(7,-.6303903)(8,.2996793)};
\draw[rust,thick,dashed] plot[mark=square*,mark size=1.6pt] coordinates {(1,-.4375)(2,-.4375)(3,-1.015)(4,-1.015)(5,-1.713775)(6,-1.713775)(7,-2.5592928)(8,-2.5592928)};
\end{tikzpicture}
\captext{Figure 2.}{CA loss minus CB loss in MWh by reported offline days. The solid line joins joint scores. The dashed line joins independent scores. Only the integer dates are candidates.}
\end{figure}

\subsection{Why the alternation clears the margin}

Let \(v_k=(11/10)^{k-1}\). Starting with \(z_1=-1\), a new peak has magnitude \(2.1v_k\) and sign opposite that of \(z_k\) in the alternating sum. Hence \(z_{k+1}=-1.1z_k\). At the same time cumulative demand rises by \(2.1v_k=21(v_{k+1}-v_k)\), proving the invariant by induction. The joint condition on even days reduces to

\[
 100(4v_k-3)>4(21v_k-20)+3
 \quad\Longleftrightarrow\quad 316v_k>223.
\]

The right-hand side is satisfied even at \(v_k=1\). On odd days replace \(4v_k-3\) by \(4v_k+3\) when testing the magnitude. For the product score the least favorable sign is the positive one. Since \(z_k\le v_k\), we have \(16P\le37-40v_k\). Even this upper bound satisfies \(100(37-40v_k)<77-84v_k\) for \(v_k\ge1\). Thus the product never approaches a change of sign closely enough to explain the alternation.

Notice how the calculation uses the product of the \emph{reported} marginal paths. A later k changes the distribution of the duration used in the independent calculation. Holding the product score fixed at its physical value would leave a negative comparator here but would answer a different question. The three physical path draws remain independent. The delay is selected using both backup paths, a dependence that enters entirely at the observation step.

\subsection{Storage and the limits of extrapolation}

The possibility of moving energy across an hour is essential to this example. In contrast, carrying energy across many days is unnecessary. Starting each day with empty storage, the dispatch can accept an eligible offer immediately before its peak and discharge the same amount at the peak. The storage balance returns to zero. This schedule also works with a zero terminal requirement. A requirement to retain a positive reserve at the end could exclude it. Similarly, an operator that must commit generation in advance may be unable to implement the minimizing schedule in a different example.

As the horizon grows the largest peak, and hence each design rating in the unscaled construction, grows as \(2.1(1.1)^{N-2}\). The reporting condition can distinguish the complete offer paths, including offers yet to occur. It could describe a retrospective coding rule or a latent path type known in advance. It does not demonstrate that a contemporaneous reporter using only the local generator's present status could cause the same alternation. Storage moves energy within days in the attaining schedule. We make no claim that interday inventory is needed.

The example with seven days gives a useful warning about sensitivity analysis. Looking only at the two endpoints finds a negative joint score at both. Since the independent comparator is always negative, that check suggests the record is adequate. The intervening even dates all give positive scores. The problem arises because each additional day adds an opportunity for one corridor or the other. The two optimized losses can both rise with the outage duration while their difference changes direction repeatedly.

\subsection{A necessary price for repeated switches}

For a nested sequence of increasing outages with fixed demand, full reoptimization and nested upgrade feasible sets, each upgraded loss is nondecreasing and bounded above by baseline. Let M be the larger upgraded loss at each successive strict winner switch. Yesterday’s larger loss cannot fall. It becomes the smaller loss today, which is strictly less than 99\% of today’s larger loss because the new gap exceeds 1\% of baseline. Therefore, after s switches from a positive starting value,

\[
M_s > (100/99)^s M_0\quad(s>0).
\]

This gives a necessary dynamic range. It is not asserted to be the tightest attainable bound. A fixed physical scale and a minimum resolvable initial loss prevent arbitrarily many switches. A uniform rescaling preserves relative materiality but can make the earliest absolute losses immaterial. An application should fix an absolute threshold before comparing alternatives.

For clarity, nesting here means a reduction in available generation can only restrict the feasible schedules for each design. Each upgrade can also reproduce the original schedule. The same argument applies to expectations when the histories can be put on a common probability space with this nesting path by path. It does not apply automatically to a change in the probability assigned to some of those histories. The initial strict winner already requires \(M_0>0.01B_0>0\), because the smaller loss is nonnegative. There is a stronger additive restriction. At a switch the smaller of today's two losses is at least yesterday's larger loss. The increase in the larger loss is therefore at least the absolute gap today. Summing over switches bounds the sum of those new gaps by \(M_s-M_0\). This makes an absolute floor especially informative. Requiring every new gap to exceed \(\eta>0\) forces \(s\eta<M_s-M_0\) for \(s>0\).

In particular, denote baseline losses at the retained switches by \(B_1,\ldots,B_s\). The telescoping inequality for \(s>0\) is

\[
 0.01\sum_{j=1}^s B_j
 <\sum_{j=1}^s |D_j|
 \le M_s-M_0.
\]

If the baseline is constant and positive, \(M_0>0.01B\) and \(M_s\le B\) force \(s<99\). Thus at most 98 switches can follow the first strict preference. The bound is sharp for abstract monotone loss pairs. Normalize B to 100. Choose \(g=1.005\), start with losses zero and g, and at each switch raise the smaller loss to g above the larger. After 98 switches the maximum is \(99g=99.495\), within the cap. This proves attainability for the scalar inequalities alone. Realizing every such pair sequence on one fixed network would be a further requirement.

With a known ceiling \(M_{\max}\) and positive initial value, the number of switches is strictly below
\(\log(M_{\max}/M_0)/\log(100/99)\) when at least one occurs. The arbitrary-horizon construction avoids a contradiction by allowing the ratio of final to initial energy to grow.

\section{How many restoration observations are sufficient?}

The daily example makes an expensive archive request look plausible. Every boundary can matter. Yet a planner who can ask a second question after seeing the first answer has a much smaller task. To quantify the difference, fix the observation menu as carefully as the dispatch model.

Suppose there are N ordered possible recovery times and the decision label is known for each candidate from a frozen model. A label can encode agreement, reversal, a winner or abstention. An allowed query asks whether full restoration occurred by a given boundary. The following result counts questions to an oracle with one latent date and truthful answers. It does not treat a full timestamp export as a single yes/no question.

\textbf{Proposition 3. Ordered observations.} Compress equal adjacent labels into R runs. Every boundary with unequal labels must be queried in a fixed schedule. Its two adjacent worlds give identical answers to every other query. Querying those boundaries also suffices because the resulting intervals are exactly the runs. The minimum is \textbf{R\ensuremath{-}1 fixed questions}. In an adaptive interview each leaf covers a contiguous interval and can contain only one run. A depth h binary tree has at most \(2^h\) leaves. Splitting by the median run boundary achieves \textbf{\(\lceil\log_2 R\rceil\)} worst-case questions. An eight-date alternating case requires seven fixed or three adaptive answers. A directly supplied authoritative timestamp resolves the date without this interview.

If up to f individual answers can be adversarially false, the fixed schedule needs \((2f+1)(R-1)\) answers when repetitions are allowed. Opposite labels need Hamming distance at least \(2f+1\), where distance counts the positions at which truthful answer strings differ. If two strings differ in at most \(2f\) positions, split those positions into two sets of size at most f. Follow the first string on one set and the second on the other. The combined transcript lies within the error allowance of both worlds. Conversely, the triangle inequality excludes a common transcript at distance greater than \(2f\) between the strings. Adjacent worlds can differ only at their boundary. Repeating each necessary threshold and voting attains the bound. Repeating a corrupted source does not supply independent evidence and cannot repair a systematically wrong ticket.

With multiple units or overlapping derates there may be no single ordered recovery. On a finite list of possible histories, give each opposite-label pair a constraint requiring at least one selected field whose answers differ. The minimum-cost solution is a test cover restricted to those pairs. If two different decisions give identical answers on every accessible field, identification is impossible from that menu. A threshold for one ticket is insufficient when an overlapping ticket still limits the resource. A changing independent comparison must be recomputed inside each candidate world.

\subsection{From a date to a decision}

For eight dates with alternating labels, first ask whether the return was by date four. If yes, ask about date two. A second yes leaves dates one and two, and a final question about date one separates them. A second no leaves three and four. The upper half works the same way. All three questions are justified by the observed answers. An analyst required to choose the dates before receiving any answer cannot anticipate the final boundary.

Now consider eight dates whose labels, in order, are CA, CA, CA, abstain, abstain, CB, CB, CA. There are only four runs, although CA appears at both ends. Three fixed thresholds at dates three, five and seven suffice. An adaptive analyst starts at date five and asks about three or seven next. Merging the two CA runs across the middle would undercount the number of possible intervals. Conversely, recovering the full date would overstate how much information the decision requires.

For a general finite list of histories \(i\) with labels \(d_i\), let \(q_j(i)\) denote the answer to field j and \(c_j\) its cost. With binary selection variables the fixed design problem becomes

\[
 \begin{gathered}\min \sum_j c_j x_j,\qquad
 \sum_{j:q_j(i)\ne q_j(i')} x_j\ge1
 \\\text{whenever }d_i\ne d_{i'},\qquad x_j\in\{0,1\}.\end{gathered}
\]

Necessity follows because an uncovered pair has identical selected answers. For sufficiency, group histories by selected answers. Each nonempty group has a unique label. This also shows what goes wrong if a ticket closure never distinguishes two overlapping resource restrictions. Their constraint has an empty sum. Adding more copies of that field cannot help.

\subsection{When one answer can be wrong}

In the eight-date construction the decision alternates. With no errors a fixed interview needs seven thresholds and a worst-case adaptive one needs three. A single potentially false answer changes those counts to 21 fixed and seven adaptive. These numbers assume a bounded number of false answers over the entire interview and permit repeated questions. They cannot be applied to persistent errors in a database.

For the adaptive computation, retain two sets A and B of dates consistent with zero and one previous incorrect answers. For an answer asserting that the date lies in S, the new sets are \(A\cap S\) and \((B\cap S)\cup(A\setminus S)\). For a negative answer replace S by its complement. Treat an empty state as vacuously resolved. At zero remaining questions, success requires at most one surviving label. With positive depth an interview succeeds if the surviving dates share one label, or some query leaves both children solvable with one fewer question. This is an exact recursion because it considers each legal first question and either answer.

Two implementations gave the same seven-question minimum, including when only the alternating label matters. The first uses sets encoded as integer masks. The second stores the mismatch count at every date. Every saved winning tree was replayed at each date with no error and with one error at every possible step. The adaptive one-error count is computational evidence, outside the Lean proof.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 8.}{Minimum adaptive questions with at most one error}\medskip \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rr@{}}\toprule
Question type & Exact date & Label only\\
\midrule
Timestamp thresholds & 7 & 7\\
Arbitrary subset questions & 6 & 3\\
\bottomrule\end{tabular*}\end{minipage}\par\medskip

For two through eight dates the minimum threshold depths with one lie were \(3,5,5,6,6,6,7\) for both the alternating label and exact identification. Equality on this range does not establish a theorem for arbitrary list lengths. In contrast there is a general separation between the two question menus. Three arbitrary-subset questions suffice for any nonconstant binary label with one lie. A threshold strategy must work on the truthful branch, which already requires at least \(\lceil\log_2 N\rceil\) questions on N alternating dates. Thus the difference in required depth grows without bound as the number of dates increases.

Arbitrary subsets let the analyst ask about parity three times. An operator answering whether a unit returned by a certain hour is answering a threshold question. This difference explains why importing an unrestricted search result would give the wrong advice.

The distinction between identification and classification is especially clear for an alternating label. Without error, a single arbitrary subset can ask directly whether the date is odd. With one lie, three copies of that question suffice by majority. Two cannot suffice even with adaptation. Restrict the candidate set to two opposite-label dates. For each date, the truth and a lie in either of the two rounds give three distinct transcripts when all branches are padded to two rounds. Six disjoint transcripts cannot fit in four. This lower bound applies to arbitrary yes-or-no questions.

For three dates, four unrestricted questions cannot identify the date against one lie. A first nontrivial split has two possibilities on one side and one on the other. After the answer favoring the pair, each of those two requires four distinct remaining transcripts (truth or one of three false answers). The other date needs one transcript because its lie was already used. Nine transcripts cannot fit into eight. Five suffice by the verified tree. This argument concerns exact date identification. Parity alone needs only three unrestricted answers.

For the fixed schedule, a single erroneous answer on eight alternating dates raises the count from seven to twenty-one. That number assumes a budget of one lie over the entire interview. Repeating a question against one systematically wrong database entry can give the same wrong answer three times. In that situation the three readings consume three errors, violating the model. A useful operational analogue of repetition would involve distinct evidence with a justified bound on common errors. No such bound is assumed to hold for an operator archive.

The value of resolving a boundary depends on the cost of choosing the wrong alternative. So far the calculation has treated every material disagreement as equally important. The next question is whether the magnitude of that disagreement can be bounded using only the amount of uncertain generation.

\section{What an unavailable megawatt-hour can change}

Fix demand and probabilities. In this section a shock reduces available generation during a specified hour. The two candidate histories now differ physically. If a record leaves the shock unresolved, the comparison bounds the resulting ambiguity. When a probability law is re-estimated from other records as well, an additional argument is needed to relate the two distributions.

\subsection{The dispatch problem}

At each bus i and hour t let generation be \(g_{it}\) between zero and its available upper bound. Served demand \(s_{it}\) lies between zero and fixed demand \(d_{it}\). Orient each edge once. With net outgoing flow denoted by \((Af_t)_i\), charge \(c_{it}\), discharge \(b_{it}\) and stored energy \(e_{it}\), impose

\[
 \begin{gathered}g_{it}+b_{it}-s_{it}-c_{it}=(Af_t)_i,\\
 e_{i,t+1}=e_{it}+c_{it}-b_{it}.\end{gathered}
\]

The storage variables have their own nonnegative bounds. Periods last one hour. Maximum total served demand minimizes \(\sum_{it}(d_{it}-s_{it})\). A transport edge permits \(|f_{ij,t}|\le F_{ij}\). In the lossless linear direct-current (DC) approximation the same flow must satisfy \(f_{ij,t}=\beta_{ij}(\theta_{it}-\theta_{jt})\) for positive susceptance \(\beta_{ij}\) and phase angles \(\theta\). We use normalized units for susceptances and phases. These equations do not certify small phase differences or feasibility under alternating-current equations.

\subsection{Any lossless transport graph and radial DC networks}

\textbf{Proposition 4. A bound for transport and radial grids.} For full-horizon minimum shedding with free curtailment, divisible energy, lossless storage, fixed initial charge and no required terminal delivery, expand the network in time. Carryover arcs represent inventory. Source capacities encode availability. If source energy falls by w, every cut capacity falls by between zero and w. Comparing the two optimal cuts proves that each grid’s optimal loss increases by between zero and w. Thus the CA-minus-CB contrast changes by at most w, since both changes have the same direction. A mixed perturbation follows by changing one coordinate at a time and summing absolute energy changes. The signed 1\% margin moves by at most 1.01w. For a product comparison derived from trajectories the same bound needs a coupling with the same expected energy discrepancy. It does not follow automatically for refitted models.

For a radial DC network, assign one angle at the root and set each child angle to the parent angle minus the oriented flow divided by its positive susceptance. Unique paths prevent conflicting assignments. Hence the same bound applies when each topology is a forest, line limits are symmetric and there are no further angle constraints. The proof leaves out ramping, minimum output, switching, reserves, commitment and reactive power.

\subsection{Building the network with prescribed initial inventory}

Here is the precise flow construction. Use one source, one collector and one node per bus and hour. For each generator draw an arc from the source to its bus-hour node with upper capacity equal to its available energy. Each served demand uses an arc from that node to the collector with capacity equal to demand. Represent each physical transport line by opposite arcs, each bounded by the rating for that hour. Cancelling any simultaneous opposing flows preserves balance and yields a signed flow within the physical limit.

For each lossless device with constant energy capacity C, introduce storage nodes \(v_1,\ldots,v_T\), one per time step. Feed \(v_1\) from the source by an arc with both bounds equal to the prescribed initial stock \(e_1\in[0,C]\). At time t connect the bus node to \(v_t\) by a charging arc and \(v_t\) to the bus by a discharge arc. Give each its separate power rating multiplied by the step length. For \(t<T\) the only remaining outgoing arc runs from \(v_t\) to \(v_{t+1}\), with capacity C. At T replace that arc by one from \(v_T\) directly back to the source, again with capacity C. Its flow is the terminal inventory. It earns no credit as served demand.

Balance at \(v_t\) now reads \(e_t+c_t=b_t+e_{t+1}\). Equal amounts of simultaneous charge and discharge can be removed without changing the stock or the bus balance. The discharge remaining after cancellation is at most the entering stock. The charge remaining fits in free space. Every schedule gives such a flow, and every such flow gives a schedule. No return arc from the collector is needed. Net source outflow equals flow into the collector because the terminal inventory returns to the source. A zero-delivery schedule always exists by retaining initial stock and using no generation.

For a set U containing the source and excluding the collector, denote outgoing arcs by \(\delta^+(U)\) and incoming arcs by \(\delta^-(U)\). If the lower and upper capacities are l and u, conservation bounds total delivery by

\[
 C(U)=\sum_{a\in\delta^+(U)}u_a-\sum_{a\in\delta^-(U)}l_a.
\]

At maximum delivery no residual path reaches the collector from the source. Otherwise augmenting along the path would improve the objective. The set reachable from the source therefore excludes the collector. Every outgoing arc of this set is at its upper bound and every incoming arc is at its lower bound, proving equality for this cut. A change in generator availability leaves every lower bound fixed. It changes each cut value by at most the energy removed.

For completeness, let \(U_0\) minimize the original cut value and \(U_1\) minimize the new one. Denote the cut functions by \(C_0,C_1\). Their minimum values satisfy

\[
 C_0(U_0)-w\le C_0(U_1)-w\le C_1(U_1)
 \le C_1(U_0)\le C_0(U_0).
\]

Demand is unchanged, so the same interval with the sign reversed bounds the increase in loss. The argument uses freely curtailable generation. Imposing minimum generation, charging losses or a terminal target could alter feasibility or conservation, and requires a separate argument.

For example, suppose an existing comparison exceeds the materiality boundary by 4 MWh. Under these transport assumptions a single correction of 3 MWh can erode the margin by at most 3.03 MWh. It leaves a positive margin. A 5 MWh correction exhausts the guarantee, which is weaker than demonstrating a switch. If one constructs a probability coupling, apply the inequality in each paired history and average the absolute changes. To certify agreement of two comparisons, repeat this step for each comparison under its own coupling.

\subsection{Protecting a margin and the obstruction from cycles}

For the same availability reduction write \(\Delta L_{CA},\Delta L_{CB},\Delta B\) for the loss increases. A sharper signed form of the margin bound follows immediately from the three nonnegative changes.

\[
 -(1+\tau)w \le \Delta (D-\tau B)
 =\Delta L_{CA}-\Delta L_{CB}-\tau\Delta B\le w.
\]

The lower bound is the relevant one if CB currently wins. Exchange the design labels to protect a CA decision. A tempting bound obtained by applying the triangle inequality separately to both upgraded losses would charge the lost energy twice. It discards monotonicity under a common source reduction.

A transport optimization can abandon a route after one generator fails while leaving unrelated routes unchanged. DC flows share angles around a cycle. A small injection at one bus may have been relieving a binding line used by a much larger transfer elsewhere. When that injection disappears, a small reduction in the large transfer might provide almost no relief. A simple mesh makes the arithmetic visible before we impose a bound on the number of lines at any one bus.

For integer k at least one, connect A to B through 2k distinct intermediate buses, each forming a two-edge path. Add edges AC and CB. Every edge has susceptance one. Path edges have rating 2, AC has rating 1, CB has rating 2. Each upgrade adds one unit to its named line rating while retaining susceptance. There are no parallel edges. The system has two uncoupled one-hour dispatch periods.

Let \(x=\theta_A-\theta_C\), \(y=\theta_C-\theta_B\). Intermediate buses have zero injection, so each path carries \((x+y)/2\). A injects \(x+k(x+y)\), C injects \(y-x\), and B receives \(k(x+y)+y\). These equations also give phase angles by setting B to zero.

\textbf{Hour one.} Demand and the A generation limit are \(3k+2\). C has one unit of capacity before the disturbance. Angles represented by (1,2) serve all demand. Losing that single unit forces y=x. Without the AC upgrade, x is at most one, so at most \(2k+1\) can be served. That value is attained at (1,1). With the AC upgrade take \(x=y=(3k+2)/(2k+1)\), between one and two. All load is served.

\textbf{Hour two.} Demand is \(2k+3\), A has limit \(2k\), and C has limit 4. Without the CB upgrade, y is at most two. If x is nonnegative, served load equals A’s injection plus y\ensuremath{-}x and is at most \(2k+2\). For negative x the same bound follows from the flow formula. The point (0,2) attains it. With the CB upgrade, (\ensuremath{-}1,3) delivers everything. Both hours use lossless DC flows without storage or commitment constraints.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 9.}{Two-hour unserved energy on the mesh, in MWh}\medskip \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rrrr@{}}\toprule
State & Base & CA & CB & Difference\\
\midrule
Before & 1 & 1 & 0 & +1\\
After losing one MWh & k+2 & 1 & k+1 & \ensuremath{-}k\\
\bottomrule\end{tabular*}\end{minipage}\par\medskip

Both rankings are strict at the 1\% threshold for every positive k. The swing is k+1. Increasing the number of paths defeats any topology-independent bound even with identical reactances. Each fixed grid remains finite. This construction changes a physical ranking under a capacity shock, distinct from the reporting artifact above. It is a DC result and makes no AC feasibility claim.

The independent nodal solver uses one variable per bus phase, each actual line limit and the full nodal balance equations. It reproduced both hours for k equal to 1, 2, 4, 8, 16, 32, 64 and 128. At k=128, unserved energy changes the contrast from +1 to \ensuremath{-}128 MWh. This is a deliberately constructed stress test.

\subsection{Exponential sensitivity with at most three lines at each bus}

\textbf{Theorem 2. A sparse family with an unbounded ratio.} For each \(m\ge1\) there is a planar, simple DC network with \(2(m+1)+1\) buses, maximum degree three and equal positive susceptances. Two alternative increases of one MW each in line ratings exchange strict preference when one MW of capacity is removed for one hour. The absolute change in the loss difference grows as \(\Theta((2+\sqrt3)^m)\) MWh. The comparison uses two independent hours of operation and the one-percent rule. The larger line limits and demand depend on m.

The preceding construction increases the degree of a bus. Can a sparse network do the same thing? Consider a ladder with columns \(0,\ldots,m\), \(m\ge1\), two rails and a rung at every column. Each edge has unit susceptance. In this subsection D denotes demand and we write the contrast out explicitly. Only the rightmost rung has rating one. All other ratings are D. Let

\[
\begin{gathered}h_0=1,\quad h_1=3,\quad h_{i+1}=4h_i-h_{i-1},\\
K=(h_m-1)/2,\quad S=K+1,\quad M=(3h_m-h_{m-1})/2,\quad D=M+S.\end{gathered}
\]

A generator P on the upper left can supply D. A generator Q on the lower right can supply one unit before the failure and zero afterward. Demand D is on the lower left. The CA upgrade raises the right rung rating by one. The CB upgrade raises the left rung rating by one. We study a one-hour dispatch, so one MW of missing capacity over this hour represents one MWh of unavailable energy.

Assign weights \(h_i,-h_i\) to the upper and lower vertices of column i. The left boundary has weighted Laplacian value \(3h_0-h_1=0\) on top. The recurrence cancels the interior values. The remaining values are \(2M,-2M\) on the right. With L the symmetric graph Laplacian, angles \(\theta\), weights w and right rung flow f directed down, nodal balance gives

\[
2Mf=(Lw)^T\theta=w^TL\theta=P+(P+Q)-h_m Q,\qquad f=(P-KQ)/M.
\]

Balanced injections admit a phase solution because the connected graph Laplacian has only constants in its kernel. No other line can carry more than D. For any edge with positive flow, take the set of vertices whose angles exceed the midpoint of its endpoint angles. Every crossing flow is outward, so the edge flow is at most the net injection inside, bounded by total generation.

Before failure \(P=M+K,Q=1\) serves D at \(f=1\). Afterward the base and CB designs serve at most M and attain it. CA serves D because \(S\le M\) gives \(D/M\le2\). The difference in unserved energy, CA minus CB, moves from zero to \(-S\). This first comparison starts at a tie. The recurrence preserves odd parity, so \(K,S,M\) are integers. Inductively \(h_i\ge3h_{i-1}>0\) implies \(h_{i+1}\ge(4-1/3)h_i\), with the initial inequality holding at equality. In particular \(2(M-S)=2h_m-h_{m-1}-1>0\). Since \(h_i\) increases at least threefold per step and the characteristic roots are \(2\pm\sqrt3\), the swing is of order \((2+\sqrt3)^m\).

\textbf{A strict reversal.} Attach one leaf to the upper left bus and move CB's increment to the leaf line, raising its rating from one to two. The leaf has no injection or demand during hour one. In a second independent hour turn off the original generators and loads, supply up to two at the leaf and demand two at the upper left. The base and CA designs each shed one while CB sheds zero. The two-hour contrast therefore moves from \(+1\) to \(1-S\), with baseline loss moving from one to \(1+S\). Both preferences exceed 1\% of their respective baselines because \(S\ge2\). Maximum degree remains three.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small\sffamily]
\draw[thick,ink](0,0)--(7,0) (0,1.35)--(7,1.35);
\foreach \i in {0,...,7}{
\draw[thick,ink](\i,0)--(\i,1.35);
\fill[ink](\i,0) circle (2.1pt) (\i,1.35) circle (2.1pt);}
\draw[teal,line width=2.3pt](7,0)--(7,1.35) node[right,midway]{CA};
\draw[rust,line width=2pt](-1.35,1.35)--(0,1.35) node[above,midway]{CB};
\fill[rust](-1.35,1.35) circle (2.5pt) node[below]{Leaf};
\node[above] at (0,1.35){$P$};
\node[below] at (0,0){Load};
\node[below] at (7,0){$Q$};
\end{tikzpicture}
\captext{Figure 3.}{The eight-column ladder with the additional leaf. CA reinforces the far rung. CB reinforces the leaf line. The leaf is idle during the capacity shock and serves the upper left bus in the second hour.}
\end{figure}

At eight columns the 16-bus ladder gives \(M=10864,D=14841,S=3977\). The \textbf{17-bus} variant moves from +1 to \ensuremath{-}3,976 MWh. Independent checks cover the original ladders from 4 to 20 buses by rational elimination and numerical optimization. The leaf argument uses separate hourly balances. We also solved the enlarged networks directly, as described below. The construction allows demand and the large ratings to grow, with the small rung binding exactly. Equal reactance does not imply equal ratings. This rules out a uniform sensitivity bound based solely on lost generation and degree. It gives no estimate for a particular operating system.

\subsection{Where the apparent gain comes from}

The first-hour bound can be read as \(P\le M+KQ\). A unit at the far end contributes one unit directly to demand. It also permits K extra units from the near generator before the monitored line binds. Conversely, after the loss, one unit of curtailed near generation relieves that line by only \(1/M\). The extra unmet demand comes from another generator that can no longer deliver its output. Energy is conserved at every bus.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 10.}{One-hour ladder dispatch at selected sizes}\medskip \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rrr@{}}\toprule
Buses & M & Demand & Swing (MWh)\\
\midrule
4 & 4 & 6 & 2\\
8 & 56 & 77 & 21\\
12 & 780 & 1,066 & 286\\
16 & 10,864 & 14,841 & 3,977\\
20 & 151,316 & 206,702 & 55,386\\
\bottomrule\end{tabular*}\end{minipage}\par\medskip

The demand column also gives the ratio of the large rating to the monitored rating. It is 14,841 to one at 16 buses and 206,702 to one at 20. Consequently the examples say little about a network with similar thermal limits across lines.

Two qualifications are important. First, the second hour supplies a deliberately small initial preference for CB. It does not amplify the hour-one shock. For the eight-column case the post-shock margin relative to baseline is \(3976/3978\), while the pre-shock margin is one relative to one. Neither denominator is the connected demand. Second, one may scale every injection, demand, limit and angle by the same positive factor, preserving all ratios while shrinking absolute magnitudes. The capacity shock and upgrade size then shrink too. Holding all quantities at realistic fixed values would be a different claim.

There is a check on the sensitivity that does not require solving the dispatch again. Suppose the right rung starts with an extra rating \(\delta\ge0\) in every design. After the loss, the base and leaf-upgraded networks can serve up to \(\min(D,M(1+\delta))\) in the demand notation of the ladder. The right-rung upgrade still serves all demand. The first-hour loss difference therefore shrinks in magnitude to \(\max(0,S-M\delta)\). At \(\delta=S/M\) the amplification disappears. In the strict version CB then wins in both states. In the eight-column example the critical addition is \(3977/10864\approx0.3661\) MW. This is 36.61 percent of the monitored rating, although it is only about 0.00247 percent of total demand. The appropriate engineering denominator matters. This calculation changes a line rating and holds demand fixed.

\subsection{What happens if all ratings are equal?}

Repeat the 16-bus experiment with every original line rated one, retaining the original demand and generator limits. CA still adds one unit to the far rung and CB adds one to the near rung. Before the failure, CA serves approximately 1.86609 MWh and CB serves 3. Afterward they serve approximately 1.36603 and 2.73205 MWh. Thus the signed loss difference moves from approximately 1.13391 to 1.36603 MWh. The absolute swing is 0.23211 MWh. Neither preference clears one percent of the very large baseline in this control.

The analogous test of the strict variant keeps CB on the leaf. The first hour now gives identical service with either upgrade in both states. The second hour contributes its original one-unit advantage to CB. There is no switch. In both controls congestion elsewhere prevents the large transfer that the lightly rated far rung previously governed. These numerical examples isolate the role of unequal thermal limits. They do not establish a general bound for uniform ratings.

The angle scale is equally consequential. With unit susceptances the largest absolute branch angle difference in the unscaled eight-column pre-failure dispatch is 10,864 in the normalized equations. Reading that number as a physical angle in radians would invalidate a small-angle approximation. Multiplying every susceptance by the same factor and dividing all angles by that factor leaves all modeled flows unchanged. This shows which part of the argument depends only on relative susceptance. It supplies no engineering justification for the required equipment or a feasible operating voltage. The construction is a statement about the linear model.

\subsection{From congestion sensitivity back to incomplete records}

Let q now be the available upper bound of Q between zero and one MW in the strict variant. The same calculation shows that the first-hour maximum delivery without the right-rung increment is \(M+Sq\). Set \(Q=q\) and \(P=M+Kq\) to attain it. The other lines remain feasible by the level-set argument. With the increment the entire demand can be served even at zero. Therefore the two-hour original loss is \(1+S(1-q)\), CA loses one and CB loses \(S(1-q)\).

Inside this interval another unit of the capacity bound would decrease CB's minimized loss at rate S. The sign of the objective derivative is negative because the constraint is being relaxed. Equivalently, the nonnegative scarcity value of that capacity is S when an unserved unit costs one. A nodal price for an additional withdrawal uses a different perturbation and sign convention. We cannot infer a negative market price from the derivative with respect to a generator limit. The distinction matters when comparing this example with the congestion prices studied by Baker and Gangammanavar (2024).

A planner may know that a reported outage is sometimes a late update without knowing which entries are late. The network reduction now yields an exact answer to the original question. We use the strict two-hour version throughout this argument. Its second hour is identical in every history.

\textbf{Theorem 3. Opposite physical preferences from identical reports.} Let the small generator be either fully available or unavailable in hour one. Suppose the reported outage probability is t, the true outage probability is p, and the only allowed error is recording an available generator as out. All other inputs are fixed and recorded correctly. The analyst knows that the unconditional hidden probability w does not exceed W. For \(0\le t\le1\) and \(W\ge0\), the sharp set of physical contrasts is

\[
 \left[1-St,\ 1-St+S\min(t,W)\right].
\]

For a feasible correction w, write \(x=S(t-w)\). The one-percent rule favors CA exactly when \(99x>101\) and CB exactly when \(101x<99\). It abstains in between, including equality. For each ladder there are identical reports and a common error budget under which one physical law favors CA by one MWh and another favors CB by one MWh. The required budget in this construction tends to zero with the length of the ladder.

\textbf{Proof.} The three possible pairs of actual and reported availability, in that order, have masses

\[
 \Pr(0,0)=t-w,\qquad \Pr(1,0)=w,\qquad \Pr(1,1)=1-t.
\]

Nonnegativity and the audit budget say exactly \(0\le w\le\min(t,W)\). Every such triple gives the same distribution of observed inputs. The true outage probability is \(p=t-w\). Averaging the two dispatch solutions gives \(L_{CA}=1\), \(L_{CB}=Sp\) and \(B=1+Sp\). Subtraction gives the stated interval including both endpoints. Substituting the baseline for each world into the two strict inequalities gives the decision bands. Using a common reported baseline instead would change those bands.

Choose \(t=W=2/S\), feasible since \(S\ge2\). With no hidden availability the expected losses on the two alternatives are one and two and the baseline is three. With all reported outages actually restored the losses are one and zero and the baseline is one. Both preferences are strict. The reported law is the same, even though the true availability rates differ. The recurrence for S implies \(2/S\to0\), completing the argument.

For the 17-bus case the two worlds differ on probability \(2/3977\), approximately 0.0503 percent of all cases. The expected amount of unavailable energy on which they differ is only \(2/3977\) MWh. The change in the expected investment difference is two MWh. A bound on false outage reports can now be evaluated directly. For example, if \(W<t\), every feasible law favors CA precisely when \(99S(t-W)>101\). For \(t=2/S\) this requires \(W<97/(99S)\). At equality one feasible world abstains.

The observer here sees the generator report, fixed design inputs and the common second hour. An independent measurement of actual served load on the original grid, a confirmed return trace or the true outage probability could distinguish the laws. The result concerns the information in a specified input archive. It does not assert that all operational telemetry could remain identical. It concerns the joint physical winner alone. With just one random generator the product law equals the joint law in each world. The manufactured dependence reversal in Section 4 is a distinct phenomenon.

This result also connects the network to the question of which timestamps to verify. If an unresolved event represents probability mass w in a historical replay, its two possible states can contribute a contrast width of \(Sw\) in this example. If a validated return by the first hour resolves that event, the interval contracts by that amount when no other restriction couples cases. On a transport grid the corresponding width for one MW over one hour is at most w MWh. Which record is worth requesting depends both on whether a decision boundary lies inside the remaining interval and on how strongly the network weights that record.

\section{Computational checks and formal verification}

The examples use constructed probability laws, deterministic loads and explicit networks. The computational checks ask whether the written reductions reproduce the answer obtained from the underlying finite problem. A second set of checks asks whether particular mathematical implications follow from the hypotheses encoded in Lean. The difference is easiest to see on the ladder. A theorem about the reduced constraint \(P-KQ=Mf\) can be correct even if the wrong line was selected when building the graph.

\subsection{Reconstructing the examples}

For the one-hour allocation bound, we allowed each cell capacity to be an integer from zero through eight and enumerated all feasible integer omission vectors. This gives \(9^4=6561\) capacity tables and \((1+2+\cdots+9)^4=4100625\) allocations. Grouping by omitted mass and taking the largest gain in each group reproduced the three-term envelope. These are capacity tables for an algebraic check. They need not be probability tables. At the illustrative probabilities, a grid of 601 masses spaced by 0.001 included both strict boundaries. Restricting the latent availability cells to hundredths produced 1,645 audit completions with all integer differences from \ensuremath{-}21 to 15 hundredths. Convex interpolation supplies the intervening values.

As a separate timing check we placed the export 48 hours before the deficit, with 75 MWh of lossless storage. We enumerated the eight binary states, applied the observation rule before rebuilding the product distribution and compared the resulting expected losses with the cell calculation. The endpoint witnesses for the audit interval satisfy the recorded lower bounds cell by cell. Preserving the total without checking those lower bounds would admit infeasible witnesses. We also verified equality of distributions in the two-hour filter control using rational probabilities.

For chronology, each day was expanded to 24 hours. Source arcs limited imports and local generation, storage nodes carried inventory, and load arcs terminated at a common sink. Whole-path probabilities were aggregated before the independent draws. We examined horizons of 2, 3, 4, 8 and 12 days and every permitted positive duration at each horizon. That gives 29 comparisons per peak sequence. In the second sequence demand triples after the second peak. Both sequences reproduced all predicted signs. Removing storage gave identical losses for the three grids. The counts describe deterministic cases with shared prefixes, so a binomial confidence interval over their success rate would have no interpretation.

For truthful searches the enumeration used every string of three possible labels of lengths one through eight. Across the strings it examined 1,007,769 fixed query subsets and checked the ordered adaptive recursion. The error-tolerant recursion uses a finite horizon that decreases on every query, including uninformative answers. Its test of impossibility enumerates all legal first queries and checks both outcomes. A saved successful interview alone would establish only an upper bound.

For DC flow we solved linear programs with phase variables, supply and served demand under the full nodal equations. The two mesh hours were optimized independently because they share no inventory or operating decisions once a design has been selected. For ladders, exact elimination of the nodal equations provided a separate check of the transfer coefficients. The largest computed first-hour change was 55,386.000001 MWh at printed precision, against an exact 55,386. The numerical checks use absolute tolerances of \(10^{-5}\) MWh for the ladder objective and \(10^{-6}\) for feasibility. The symbolic derivation determines the exact numbers. Rounding a numerical solver output would be inadequate to establish equality at a strict boundary.

\subsection{A direct test of the strict reversal}

A separate implementation numbers buses along the two rails separately and includes the extra leaf in every solve. It introduces a signed flow variable for every edge together with an equation equating that flow to its angle difference. It never imposes the derived inequality on P. For each of nine ladder lengths it tests both states of the small generator, all three network designs and both hours. It repeats these solves at four spare ratings, expressed as fractions \(0,1/2,1,5/4\) of \(S/M\). All 432 optimization problems satisfied the feasibility and loss checks.

For the 17-bus case, at zero spare rating the original grid loses 3,978 MWh after the outage. CA loses one and CB loses 3,977. At half the critical spare rating the original grid loses 1,989.5 MWh. The contrast is then \ensuremath{-}1,987.5 MWh. At the critical rating or above, losses return to one on the original grid, one with CA and zero with CB. This last comparison is a negative control for the proposed mechanism. It changes the capacity of the binding line while retaining the topology, demand and generator locations.

\subsection{Which claims have Lean support?}

The companion uses Lean 4.37.1 with its standard library. It contains 63 named theorem targets under the namespace Reversal. We describe several statements in ordinary mathematical terms to make the translation visible. The companion gives the fully quantified types, definitions and transitive axiom report for every target.

\textbf{Reporting.} The declaration \emph{fixedMass} treats available cell masses as nonnegative rationals and assumes that the proposed total omission lies between zero and their sum. It characterizes existence under the encoded strict inequalities. The expression for the independent physical contrast has a separate derivation. The theorem \emph{identifiedSet} quantifies over a rational score and asserts the equivalence between feasibility under the specified numerical audit constraints and membership in the closed interval \([-63/4,45/4]\). The real extension uses the convexity argument above. A proof about the cell totals cannot establish that these are the right audit constraints for a given market.

\textbf{Chronology and information.} The declarations \emph{mildStep}, \emph{mildInvariant} and \emph{mildFlip} handle the progress of the peak sequence and the strict inequalities. The chronological interpretation and feasibility of the operating policy are written arguments. The declarations \emph{boundaryQueries} and \emph{uniqueSeparator} address fixed thresholds. The development uses dates zero through N inclusive, so a list of eight dates corresponds to highest index seven. The capacity result \emph{depthCapacity} concerns ordered splits. It does not verify the implementation of the search with a false answer.

\textbf{Networks.} The cut comparisons in \emph{cutChange} and \emph{transportBound} use inequalities between optimal cut values. The tree step is \emph{radialEdge}. The explicit two-hour mesh has separate bounds and witnesses culminating in \emph{strictDC}. For the ladder, \emph{harmonicStep}, \emph{ladderGrowth}, \emph{ladderSize}, \emph{ladderBound}, \emph{ladderDispatch}, \emph{ladderStrict} and \emph{sixteenBuses} check recurrence identities, growth, reduced dispatch implications, strictness and the eight-column numbers. The full Laplacian argument, the level-set proof for the remaining lines and the construction of the leaf are supplied in the text. A reviewer should check the graph-to-equation translation separately.

\textbf{Identical reports.} The six declarations \emph{expectedContrast}, \emph{correctionWidth}, \emph{decisionBand}, \emph{commonReport}, \emph{oppositeWorlds} and \emph{leafExample} verify the rational score, the effect of a correction, the margin tests, the three-cell arithmetic and the endpoint witnesses. The attainment of the interval for real probabilities follows from the explicit distribution. The two additional declarations \emph{switchBudget} and \emph{switchCeiling} give the normalized constant-baseline induction.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\sffamily\linespread{1.08}\selectfont\setlength{\tabcolsep}{3pt}\captext{Table 11.}{Proof coverage and remaining evidence}\medskip \begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
Claim & Lean & Other evidence\\
\midrule
Proposition 1 and Corollary 1 & Rational bounds & Enumeration and reporting rule\\
Proposition 2 & Rational interval & Real mixtures and audit assumptions\\
Theorem 1 & Recurrences and signs & Path probabilities and storage feasibility\\
Proposition 3 & Thresholds and split capacity & Ordered interview and noisy search\\
Proposition 4 & Cut inequalities and tree step & Flow equivalence and cut proof\\
Theorem 2 & Reduced ladder arithmetic & Full network, angles and leaf dispatch\\
Theorem 3 & Rational scores and witnesses & Observation model and real interval\\
\bottomrule\end{tabularx}\end{minipage}\par\medskip

\subsection{What passed and what remains outside the proof}

Two clean builds under the existing pin produced byte-identical proof exports. Across the targets the transitive axiom audit reported only propositional extensionality, classical choice and quotient soundness. Standard and hardened Lean checked the module and the export. They share a kernel family. Con-ron and con-leche each accepted 4,153 declarations in verified mode. Nanoda reported 4,492 with its own counting convention. These totals include dependencies. The export runs all rely on the same exporter.

The installed Lean4Lean executable could not read the module header. A locally adapted build replayed 322 declarations including the 55 targets. The compatibility patch, revision, dependency information and earlier controls are supplied so that readers can assess this additional check. The unmodified executable's failure remains part of the record. Deliberate changes to a sign, the search capacity and the mesh formula failed to prove. A boundary mutation also failed, and an empty axiom allowance rejected the actual proof dependencies.

These checks narrow the scope of possible arithmetic or proof errors. They do not decide whether a definition represents the intended engineering question. There has been no independent formal comparison of the specifications with an operator model. The strongest remaining challenges concern that translation and the relevance of the constructed histories.

\section{From a mathematical ambiguity to a field test}

Consider the evidence a planner could reasonably request before rerunning a large study. If the competing histories disagree on whether a unit was still derated during a peak, a documented trajectory of available capacity may suffice. If they disagree on whether a particular return coincided with an export opportunity, an aggregate count of missing returns cannot place the extra energy on the correct side of the comparison. The one-hour calculation gives a concrete reason to prioritize the latter cases. Only one-sided shortages have a direct weight in the joint contrast there. The independent comparison needs additional care.

\subsection{Why hours without a shortage can still matter}

Return to the one-hour example. Imagine two possible corrections to the analyst's input table. Each restores availability of mass \(\epsilon\) in a single cell, while leaving the recorded deficits fixed. In 10 this lowers the joint contrast by \(75\epsilon\). In 00 it leaves the joint contrast unchanged. Either correction increases the availability marginal by exactly \(\epsilon\), so either changes the product contrast by \(75(q-p)\epsilon\). Availability measured outside a shortage can reappear beside one when the paths are drawn independently.

For instance, take the original physical cell probabilities and hide all the available mass except 0.03 in cell 01. The reported joint contrast is \(75(0.03)=2.25\) MWh. The product contrast is \(-15(0.03)=-0.45\) MWh, inside the abstention band. Now recover 0.02 of available probability in 00, which has capacity 0.21. The joint contrast remains 2.25 MWh. The product becomes \(-15(0.05)=-0.75\) MWh. The joint-versus-product label has changed from an inconclusive comparison to a strict reversal without any change in the deficit cells. Both tables can come from one-sided masking of the independent physical law.

This distinction changes what to request. If the sole goal is the physical joint winner and an audit fixes total availability, a bound on the difference of hidden masses in the two discordant cells can settle it. If the goal includes the benchmark estimated from the archive, one must also control the marginal used to construct it. A record with zero direct loss can matter for the second question while being irrelevant to the first.

\subsection{A first validation record}

An informative record would follow a single resource through two overlapping restrictions. Suppose a unit rated at 100 MW is limited to 40 MW by one restriction and to 70 MW by another. Under a most-restrictive-limit rule, clearing the first raises available capacity to 70 MW. Coding that event as full restoration creates a 30 MW error until the second restriction clears. If each entry instead reports an incremental reduction, the calculation is different. The example is hypothetical. A field dictionary and a worked revision history would tell us which operation, if either, is appropriate.

For a first test we would request a stable pseudonymous unit identifier, ticket and revision identifiers, effective start and end times, time of publication, the capacity basis of each limit, the available MW following each revision and a way to verify full clearance. Timestamps need a specified zone and an explicit rule for interval boundaries. Measurements of production alone cannot certify availability because an available generator can be dispatched below its limit. An outage entered late can describe an earlier physical change. Preserving both clocks lets a study distinguish the historical reconstruction from the information a planner actually had.

A single resolved trace from ERCOT or CAISO could establish how to interpret a documented example. It would give no denominator for estimating prevalence. In particular, sampling only records that were revised would favor large discrepancies. An audit intended to estimate frequency needs unaffected periods and a defensible selection mechanism. A blank end field on an ongoing outage should remain unresolved until its meaning is known. Neither of the binary values in the masking example is a default imputation rule.

\subsection{A prospective ranking test}

A useful empirical design would fix the two increments, base network, weather years reserved for testing, operating policy, sign convention, relative and absolute margins and exclusion rules before inspecting test outcomes. The analyst would assemble one view as available at the study cutoff and a second view based on independently confirmed effective availability. Where a return remains uncertain, both views should retain intervals or allowable capacity paths with explicit provenance. A point estimate should only be used when the meaning of its timestamp is established.

Run both designs on matching load, renewable output and weather histories. For the independent comparator decide in advance which paths are redrawn within which weather strata and which common drivers remain fixed. Recompute the marginal path distributions separately for the two views. Then retain all four decisions, including abstentions. A switch in the reported comparison that disappears under validated reconstruction is a candidate reporting effect. A persistent physical disagreement with the independent model can still reflect a misspecified comparator. Neither observation alone identifies a causal failure mechanism.

The evaluation should report how many candidate cases remain unresolved and how the result changes if every unresolved case is assigned its most adverse feasible label. If uncertain cases share a common restoration process, assigning them separately may yield only an outer bound. Estimation of a frequency would require a defined population and a method for handling dependence among outages within weather episodes. Repeated observations from one storm cannot be counted as independent weather replications.

\subsection{What could overturn the practical interpretation?}

Several observations would weaken the case for extensive further collection. If validated records narrow every admissible duration to a single decision run, extra timing detail has no value for that model's ranking. If a trace shows the apparent delay is purely administrative and the dispatch input already uses the effective return, the selective-delay example does not describe the study. If all relevant networks have sufficient slack, a transfer sensitivity computed at a binding constraint may never be realized. These outcomes would be informative even if no reversal were found.

The opposite risk is to regard an isolated observed switch as typical. Both synthetic constructions intentionally position scarce energy where it distinguishes two investments. The chronological example chooses a reporting rule using the backup configuration. The exponential example uses a large transfer, one small binding line and a second hour that supplies a small offset. Physical protections, security-constrained dispatch, ramping, unit commitment, line losses, voltage limits and alternative generation could all change the ranking. A calibrated application should examine those mechanisms before interpreting a calculated loss difference as an investment recommendation.

\section{Conclusion}

Incomplete outage records can lead a planner to select the transmission upgrade that leaves more demand unserved. In the 17-bus example, the same distribution of outage reports supports two opposite investment decisions. If every reported outage is genuine, CA saves one MWh more than CB in expectation. If a small generator has already returned whenever the record still shows it offline, CB saves one MWh more than CA. Both preferences clear the study's materiality threshold. An analyst could observe that distribution without sampling error and still choose the wrong line.

The two explanations differ on just \(2/3977\) of the probability mass, about 0.0503 percent. The reason so little can matter is physical. While the small generator is running, its injection relieves a congested line and allows a much larger generator elsewhere to reach the load. A late restoration report hides both contributions. Giving every original line the same rating eliminates the reversal in this example. The fraction therefore illustrates why a completeness target alone cannot guarantee a ranking across networks. It gives no estimate of how often a reporting error changes a real investment decision.

What would settle the choice? In the ladder, an independent measurement of the small generator's true outage rate would distinguish the two explanations. In the one-hour audit, even an exact availability rate leaves the difference in expected unserved energy anywhere from \(-15.75\) to \(+11.25\) MWh. There the missing fact is which area needed power when the unreported capacity was available. A useful audit must recover the coincidence between restored capacity and the opportunity to deliver it.

Timing determines where to look for that evidence. In the storage example, checking the first and seventh possible return dates gives the same answer and misses three reversals in between. Yet a planner need not reconstruct every hour. When a single return time is uncertain, the decisive observations are those that separate adjacent intervals with different investment conclusions. Once all remaining dates give the same decision, greater precision about that return cannot change the choice.

For an actual planning study, the first test is to replay the same demand and weather histories twice, once with the records available at the study cutoff and once with independently confirmed changes in available MW. The comparison should preserve partial returns and overlapping restrictions. If the ranking changes, the planner can trace the difference to the hours and constraints that made the restored capacity valuable. If several histories remain credible, a planner can justify a reliability preference only if the same line wins by the required margin across all of them. Otherwise, the study should identify the unresolved restoration that could change the decision and request that evidence before recommending either line.

\section*{Research materials}

The accompanying archive contains the editable manuscript, the Lean source and pinned toolchain version, proof exports, verification logs and synthetic experiments. The examples use no operator event records.

\small\linespread{1.10}\selectfont\setlength\parindent{0pt}\setlength\parskip{6pt}

\section*{References}

Baker, K., \& Gangammanavar, H. (2024). \emph{Locational marginal prices obey DC circuit laws}. \href{https://arxiv.org/abs/2403.19032}{arXiv:2403.19032}.

Candler, J. (2026). \emph{When do outage records identify the better transmission upgrade?} \href{https://doi.org/10.5281/zenodo.25832356}{Zenodo}.

Çınkır, Z. (2015). \emph{Effective resistances, Kirchhoff index and admissible invariants of ladder graphs}. \href{https://arxiv.org/abs/1503.06353}{arXiv:1503.06353}.

de Bontridder, K. M. J., Halldórsson, B. V., Halldórsson, M. M., Hurkens, C. A. J., Lenstra, J. K., Ravi, R., \& Stougie, L. (2003). Approximation algorithms for the test cover problem. \emph{Mathematical Programming, 98}, 477–491. \href{https://doi.org/10.1007/s10107-003-0414-6}{Article}.

Energy Systems Integration Group. (2021). \emph{Redefining resource adequacy for modern power systems}. \href{https://www.esig.energy/wp-content/uploads/2022/12/ESIG-Redefining-Resource-Adequacy-2021-b.pdf}{Report}.

Ford, L. R., Jr., \& Fulkerson, D. R. (1956). Maximal flow through a network. \emph{Canadian Journal of Mathematics, 8}, 399–404. \href{https://doi.org/10.4153/CJM-1956-045-5}{Article}.

Hörsch, J., Ronellenfitsch, H., Witthaut, D., \& Brown, T. (2018). Linear optimal power flow using cycle flows. \emph{Electric Power Systems Research, 158}, 126–135. \href{https://doi.org/10.1016/j.epsr.2017.12.034}{Article}.

Hu, T. C., \& Tucker, A. C. (1971). Optimal computer search trees and variable-length alphabetical codes. \emph{SIAM Journal on Applied Mathematics, 21}, 514–532. \href{https://doi.org/10.1137/0121057}{Article}.

Masten, M. A., \& Poirier, A. (2020). Inference on breakdown frontiers. \emph{Quantitative Economics, 11}, 41–111. \href{https://doi.org/10.3982/QE1288}{Article}.

Molinari, F. (2008). Partial identification of probability distributions with misclassified data. \emph{Journal of Econometrics, 144}, 81–117. \href{https://doi.org/10.1016/j.jeconom.2007.12.003}{Article}.

Murphy, S., Sowell, F., \& Apt, J. (2019). A time-dependent model of generator failures and recoveries captures correlated events and quantifies temperature dependence. \emph{Applied Energy, 253}, 113513. \href{https://doi.org/10.1016/j.apenergy.2019.113513}{Article}.

Pelc, A. (2002). Searching games with errors—Fifty years of coping with liars. \emph{Theoretical Computer Science, 270}, 71–109. \href{https://doi.org/10.1016/S0304-3975\%2801\%2900303-6}{Article}.

Rivest, R. L., Meyer, A. R., Kleitman, D. J., Winklmann, K., \& Spencer, J. (1980). Coping with errors in binary search procedures. \emph{Journal of Computer and System Sciences, 20}, 396–404. \href{https://doi.org/10.1016/0022-0000\%2880\%2990014-8}{Article}.

Schäfer, B., Pesch, T., Manik, D., Gollenstede, J., Lin, G., Beck, H.-P., Witthaut, D., \& Timme, M. (2022). Understanding Braess’ paradox in power grids. \emph{Nature Communications, 13}. \href{https://doi.org/10.1038/s41467-022-32917-6}{Article}.

Strake, J., Kaiser, F., Basiri, F., Ronellenfitsch, H., \& Witthaut, D. (2019). Non-local impact of link failures in linear flow networks. \emph{New Journal of Physics, 21}. \href{https://doi.org/10.1088/1367-2630/ab13ba}{Article}.

Witthaut, D., \& Timme, M. (2013). Nonlocal failures in complex supply networks by single link additions. \emph{European Physical Journal B, 86}, 377. \href{https://arxiv.org/abs/1305.2060}{Preprint}.

\normalsize\linespread{1.20}\selectfont
\setlength{\parskip}{4pt}
\Needspace{12\baselineskip}
\section*{Human + AI collaboration}

Justin Candler framed the research question and directed the study. He asked which restoration records would settle a disputed transmission ranking and chose to defer empirical claims until independently confirmed outage histories become available.

OpenAI Codex, identified by Candler as Astra 6.3, helped develop the mathematical arguments, implemented the synthetic experiments and Lean proofs, and drafted and revised the manuscript. Google Co-Scientist challenged the constructions, searched for related results and reviewed the full initial draft.

One objection changed the argument of the paper. Co-Scientist pointed out that a generator failure could reverse a ranking even if every record were accurate. Theorem 3 addresses the missing link by constructing two probability laws over physical histories with the same distribution of reports and opposite investment preferences.

The formal checks apply to the statements listed in the companion. Independent human peer review and validation against operator records remain open.
\end{document}